\RequirePackage{fix-cm}
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,geometry,fancyhdr,xcolor,graphicx,tikz}
\usepackage[unicode,pdfencoding=auto]{hyperref}
\definecolor{ink}{HTML}{192839}
\definecolor{sea}{HTML}{01655E}
\definecolor{blue}{HTML}{265694}
\definecolor{slate}{HTML}{50667B}
\definecolor{rulegray}{HTML}{C6D3DE}
\definecolor{pale}{HTML}{E7F3F1}
\hypersetup{pdftitle={Small-budget covering probabilities and capacity decay for Gaussian readout of the toric code},
 pdfsubject={Quantum information theory and quantum error correction},pdfauthor={Rui Hao},
 colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,bookmarksopen=true,bookmarksopenlevel=0,
 pdfdisplaydoctitle=true}
\newcommand{\headerfont}{\sffamily\fontsize{9pt}{11pt}\selectfont\color{slate}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height .45pt\hfill}}
\renewcommand{\footrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height .45pt\hfill}}

\fancypagestyle{opening}{\fancyhead{}\renewcommand{\headrule}{}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}{-3.0ex \@plus -.8ex \@minus -.2ex}{1.3ex \@plus .2ex}{\normalfont\sffamily\Large\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}{-2.1ex \@plus -.6ex \@minus -.15ex}{.8ex \@plus .2ex}{\normalfont\sffamily\large\bfseries\color{sea}}}
\renewcommand{\tagform@}[1]{\maketag@@@{\sffamily\small\color{slate}(#1)}}
\makeatother
\newtheoremstyle{key}{8pt}{7pt}{\normalfont}{}{\sffamily\bfseries\color{sea}}{.}{.6em}{}
\theoremstyle{key}
\newtheorem{mainthm}{Theorem}

\newtheorem{mainprop}[mainthm]{Proposition}
\newtheorem{lemma}{Lemma}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\id}{\mathbf 1}
\newcommand{\T}{\mathcal T}
\newcommand{\G}{\mathcal G}
\newcommand{\F}{\mathcal F}
\newcommand{\coh}{\mathcal S}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\eps}{\varepsilon}
\newcommand{\poly}{\lesssim_L}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\arctanh}{\operatorname{arctanh}}
\newcommand{\prb}[1]{\Prob\!\left\{#1\right\}}
\newcommand{\figlabel}[1]{{\sffamily\bfseries\color{sea}#1}}

\begin{document}
\thispagestyle{opening}
\pdfbookmark[1]{Abstract}{abstractpage}
\noindent{\headerfont\bfseries\color{sea} QUANTUM INFORMATION THEORY\hfill QUANTUM ERROR CORRECTION}\par
\vspace{3pt}\noindent{\color{sea}\rule{\linewidth}{.85pt}}\par
\vspace{6pt}
{\raggedright\sffamily\bfseries\color{ink}\fontsize{18.7pt}{22pt}\selectfont
\noindent Small-budget covering probabilities and capacity\\
decay for Gaussian readout of the toric code\par}
\vspace{7pt}
\noindent{\sffamily\large Rui Hao}\par
\vspace{8pt}
\begingroup\small\setlength{\parindent}{0pt}
\textbf{Abstract.}
An encoder sees the positions of Gaussian pointers coupled to the horizontal edges of an \(n\times n\) toric code. A receiver retains the whole physical output and gets one of \(M\) classical messages. We study the largest probability \(P_M(t)\) that one of \(M\) orthogonal maps between the physical sectors attains overlap at least \(t\) on the two measured logical columns. For squared displacement-to-noise ratio \(\tfrac32\ln n\) and fixed \(0<t<1\), we prove
\[
 \ln P_M(t)=\ln M-\tfrac54 n\ln n-\tfrac12 n\ln\ln n+O_t(n)
 \qquad (1\le M\le n^n).
\]
For larger alphabets we bound the exponent on the \(n\ln n\) scale. At \(\ln M/(n\ln n)\to9/4\) this exponent vanishes. The event used to prove this has vanishing probability. A separate estimate at a decreasing overlap threshold gives
\(-\ln Q_M^*=\Theta_{R_0}(\sqrt n\ln n)\) uniformly for \(n^n\le M\le n^{R_0 n}\) and fixed \(1\le R_0<5/4\), where \(Q_M^*\) is the optimal unassisted quantum capacity per block. The upper bounds allow joint recovery on all physical qubits and randomized encoding of the entire position record.
\par\endgroup
\vspace{5pt}
\noindent{\sffamily\fontsize{8.8pt}{11.4pt}\selectfont\color{slate}
No permission is granted to use this manuscript or supplementary materials for training or fine-tuning AI models without the rights holder’s express written consent.\par}
\section{Introduction}\label{sec:intro}
A classical message can guide quantum recovery even when the receiver retains every measured qubit. At a small communication budget a recovery may attain a fixed overlap on rare records or attain a smaller overlap on most records. These two effects lead to different asymptotic estimates.

We consider one logical qubit of the toric code \cite{kitaev,dennis} and a fixed Gaussian position instrument \cite{dressel}. The setup belongs to the study of classical assistance for quantum channels \cite{winter}. Information about a measurement outcome also enters quantum decoding through soft information \cite{pattison}. Here the encoder can process all \(n^2\) real positions within one block. The receiver can operate coherently on the physical system before reading any further observable.

The earlier paper \cite{companion} compares messages that retain signs with those restricted to magnitudes. For unrestricted position messages it gives
\begin{equation}\label{eq:interval}
  \tfrac74\le C_{\rm pos}(F)\le C_{\to1}(F)\le3 .
\end{equation}
Here \(F\) is the class of encoders in Section~\ref{sec:model}. Each coefficient is the infimum of the limsup of the transmitted bit count divided by \(n\log_2 n\), over sequences with \(\liminf Q>0\) or \(Q\to1\), respectively. The earlier converse gives superpolynomial capacity decay at every fixed rate below \(7/4\) \cite[Thm.~1]{companion}. Here we determine its logarithmic order on a smaller interval. We also quantify how rarely a recovery can reach a prescribed overlap. The proofs below are self-contained and leave \eqref{eq:interval} unchanged.

The converse uses a matrix estimate for one row. Once a row has been contracted, the remaining rows form an auxiliary space of growing dimension. The bounds are uniform in that dimension. We refine the Gram matrix and weighted Walsh arguments of \cite{companion} in two ways. At a fixed threshold we sum the singular-value layers with their actual weights to retain the factor \((\ln n)^{-1/2}\) per row. At a decreasing threshold we control the ranks at both ends of a matrix compression. This second step gives the logarithmic factor in the capacity decay.

\clearpage
\section{The measured block and the message}\label{sec:model}
\subsection{Physical sectors}
Let \(n\ge3\). On a square torus label the horizontal and vertical edges out of vertex \((j,i)\) by their \(Z\)-basis signs \(s_{ji}\) and \(a_{ji}\), respectively. Indices are periodic. The plaquette constraint reads
\[
 a_{j,i+1}=s_{ji}s_{j+1,i}a_{ji}.
\]
Consequently all horizontal row products equal a common logical sign \(b\in\{+1,-1\}\). Fix the vertical cycle product to \(+1\). Given the horizontal signs, the first vertical column can be any string of product \(+1\). The recursion then determines all vertical signs and closes around the torus. Each allowed array has \(d=2^{n-1}\) completions.

Take the normalized equal superposition of the completions of each array. These vectors are orthonormal since the horizontal arrays are distinct. The equal superposition over the arrays with common sign \(b\) satisfies every star and plaquette constraint and gives the corresponding logical basis state. The completion vectors identify the physical support isometrically with a product of \(n\) row spaces of dimension \(d\) each. Write \(\mathcal H_b\) for that full sector. This identification is independent of the pointer outcomes.

\subsection{Pointer amplitudes}
Throughout, \(L=\ln n\) and \(r>0\) satisfies \(r^2=3L/2\). Each horizontal edge couples independently to a real pointer of position variance one. In units with \(\hbar=1\), the translation \(\exp(-irZ\otimes P)\) acts with pointer momentum \(P\). If the edge sign is \(s\), the final position amplitude is \(\sqrt{\gamma(z-rs)}\), where \(\gamma\) is the standard Gaussian density. Set
\begin{equation}\label{eq:mu}
 c=e^{-r^2/2}=n^{-3/4},\qquad
 \mu(\dd z)=c\cosh(rz)\gamma(z)\dd z,\qquad
 h=\tanh(rz),\quad v=\sech(rz).
\end{equation}
The amplitude relative to the square root of \(\mu\) is \(\sqrt{1+sh}\).
Write \(\Prob,\E\) for probability and expectation under the appropriate product of \(\mu\). The density of \(h\) on \((-1,1)\) is
\begin{equation}\label{eq:density}
 \frac{c}{r\sqrt{2\pi}}(1-h^2)^{-3/2}
 \exp\!\left(-\frac{(\arctanh h)^2}{2r^2}\right).
\end{equation}
In particular,
\begin{equation}\label{eq:small}
 \E h=0,\quad \E v=c,\quad
 \eta:=\E v^2\asymp c/\sqrt L,\qquad
 \prb{|h|\le x}\asymp cx/\sqrt L\quad(0<x\le1/2).
\end{equation}
For the third estimate, substitute \(w=rz\) in \(c\int\sech(rz)\gamma(z)\dd z\). The last estimate follows from \eqref{eq:density} uniformly on the indicated interval.

Let \(\Pi_b\) project onto row strings of product \(b\). With a superscript for the row, the physical columns are
\begin{equation}\label{eq:columns}
 \phi=\bigotimes_{i=1}^n
 \begin{pmatrix}\sqrt{(1+h_i)/2}\\ \sqrt{(1-h_i)/2}\end{pmatrix},
 \qquad \psi_b=\sqrt2\,\Pi_b\phi,\qquad
 \Psi_b=\bigotimes_{\ell=1}^n\psi_b^{(\ell)} .
\end{equation}
The two columns are generally unnormalized. Put \(H_\ell=\prod_i h_{\ell i}\). Then
\(\|\psi_b^{(\ell)}\|^2=1+bH_\ell\), so
\(\|\Psi_+\|\|\Psi_-\|=\prod_\ell\sqrt{1-H_\ell^2}\le1\).

\subsection{Classical encoding and quantum capacity}
An encoder samples a single label \(y\) from a measurable kernel \(\{f_y(z)\}_{y=1}^M\) on the full record, with \(f_y\ge0\) and \(\sum_y f_y=1\). The cost is \(\lceil\log_2 M\rceil\) bits, including any failure label. Positions, signs, magnitudes and orbit information all count toward the budget if transmitted. The receiver gets the entire postmeasurement system and the label, with no postselection or free side information. Local ancillas are independent of the record. Each block is measured and labelled separately. The unassisted quantum capacity \(Q\), in qubits per block, allows coding across independent repetitions.

For an input with logical populations \((\alpha,1-\alpha)\), the density of the record relative to \(\mu^{\otimes n^2}\) and the label probabilities are
\begin{equation}\label{eq:actual}
 D_\alpha=\alpha\|\Psi_+\|^2+(1-\alpha)\|\Psi_-\|^2,
 \qquad \Pr_\alpha(Y=y)=\E[f_y D_\alpha].
\end{equation}
The coherence terms have zero trace because the physical sectors are orthogonal. Conditional on all magnitudes, the reference signs are independent and fair. Thus \(\E[D_\alpha\mid |z|]=1\). Magnitude events have the same probability under both laws.

Let \(\mathcal K_z\) have the two columns \(\Psi_+,\Psi_-\). The receiver's channel is
\[
 \rho\longmapsto\bigoplus_{y=1}^M \E[f_y(z)\mathcal K_z\rho\mathcal K_z^\dagger].
\]
In particular, its cross operator on each label and its total coherence are
\begin{equation}\label{eq:coh}
 B_y=\E[f_y\ket{\Psi_+}\bra{\Psi_-}],\qquad
 \coh=\sum_y\|B_y\|_1 .
\end{equation}
The columns already contain the square roots of the likelihoods. An extra factor \(D_\alpha\) in \eqref{eq:coh} would count the likelihood twice. Write \(\coh_M^*\) and \(Q_M^*\) for the respective suprema over the allowed kernels with at most \(M\) labels. We use unnormalized Schatten norms, so \(\|C\|_p^p=\sum_j s_j(C)^p\). We write \(\|\cdot\|_F\) for the Frobenius norm and \(\|\cdot\|_{\op}\) for the operator norm.

\begin{lemma}[Capacity and coherence]\label{lem:cap}
For binary entropy \(h_2\) in bits, \(0\le\coh\le1\) and
\begin{equation}\label{eq:cap}
 1-h_2((1-\coh)/2)\le Q\le h_2(\coh/2).
\end{equation}
\end{lemma}
\begin{proof}
The norm product in \eqref{eq:columns} bounds \(\coh\) by one. In each label the receiver sends the two singular bases of \(B_y\) to a common auxiliary basis while retaining a separate logical sign. Tracing out the auxiliary space preserves the populations and multiplies the coherence by \(\coh\). The coherent information of this qubit dephasing channel at the maximally mixed input gives the lower bound \cite[Prop.~7]{devetak}.

In a Stinespring dilation let \(\rho_\pm\) be the two environment states. Their root fidelity \(\|\sqrt{\rho_+}\sqrt{\rho_-}\|_1\) equals \(\coh\). Indeed, for the two pure output vectors with coefficient matrices \(C_\pm\), the receiver's cross operator is \(C_+C_-^\dagger\). Polar decomposition gives this identity since the opposite reduced states are the transposes of \(C_\pm^\dagger C_\pm\).
For \(m\) uses, dephasing the logical input string leaves the environment unchanged and pinches the receiver output. The coherent information can only increase. For a classical string \(B^m\) it equals \(H(B^m\mid E^m)\) by conditional purity and is at most \(\sum_j H(B_j\mid E_j)\) by the chain rule and strong subadditivity.

For any prior \((p,1-p)\), there is a measurement on the environment with classical root fidelity \(\coh\) for the two states \cite{fuchs}. For invertible \(\rho_+\), measure in an eigenbasis of the positive solution \(D\) of \(D\rho_+D=\rho_-\). The classical sum of square roots is \(\tr D\rho_+=\coh\). Approximation and compactness of bases give the singular case. Guessing from this measurement has error at most \(\sqrt{p(1-p)}\coh\le\coh/2\), by bounding each minimum by a geometric mean. Data processing and Fano's inequality bound each conditional entropy by \(h_2(\coh/2)\). Regularization over \(m\) gives the upper bound.
\end{proof}

\section{Covering the measurement records}\label{sec:theorems}
For a real orthogonal map \(U:\mathcal H_+\to\mathcal H_-\) define
\begin{equation}\label{eq:cover}
 g_U(z)=\langle\Psi_-(z),U\Psi_+(z)\rangle,\qquad
 P_M(t)=\sup_{U_1,\ldots,U_M}\prb{\max_{j\le M}g_{U_j}(z)\ge t}.
\end{equation}
The maps are chosen before observing the record. They can couple all rows. For a hit at \(0<t<1\), set \(a=-\ln t\). Since \(\prod_\ell(1-H_\ell^2)\ge t^2\), we have \(\sum_\ell H_\ell^2\le2a\). Both squared column norms are at most \(\exp(\sum_\ell |H_\ell|)\), and their product is at least \(t^2\). Consequently,
\begin{equation}\label{eq:compare}
 t^2 e^{-\sqrt{2na}}\le D_\alpha\le e^{\sqrt{2na}}
 \qquad\text{on the union of hits}.
\end{equation}
A null hit event remains null. For positive hit probabilities the logarithms under the two laws differ by at most \(O_t(\sqrt n)\), uniformly in the family and input at fixed \(t\). For a comparison in absolute probability, independence and the second moments of the two squared norms give
\(\E|D_\alpha-1|\le\sqrt{[1+(1-\eta)^n]^n-1}=o(1)\).

\begin{lemma}[Counting the failure label]\label{lem:convert}
For \(0<t<1\) and every positive integer \(M\),
\begin{equation}\label{eq:convert}
 \coh_M^*\le t+(1-t)P_M(t),\qquad
 \coh_{M+1}^*\ge tP_M(t).
\end{equation}
\end{lemma}
\begin{proof}
Each \(B_y\) is real. Its trace norm equals \(\tr(U_y B_y)\) for an orthogonal map, by extending the polar isometry on the null spaces. The convex combination \(\sum_y f_y(z)g_{U_y}(z)\) is at most the largest score at that record. This maximum is at most one on the hit set and at most \(t\) elsewhere.

Conversely, send the index of the first hit. For this index apply \(U_j\) on the positive sector and the identity on the negative sector, storing the logical sign in a separate qubit. Discard the common physical register. Reserve one further word on a miss, where the receiver keeps just the logical populations. The isometries extend to a trace-preserving recovery on the physical space. The restored off-diagonal multiplier is \(\sum_{j=1}^M\tr(U_jB_j)\), bounded above by \(\coh\) and below by \(t\) times the hit probability. Taking the supremum proves the claim.
\end{proof}
The extra word costs at most one more bit. By \eqref{eq:cap}, a capacity bounded away from zero forces \(\coh\) to be bounded away from zero. Take a fixed \(t\) below that bound in \eqref{eq:convert}. In the other direction, if coverage stays bounded away from zero at fixed \(t\), the extra word suffices to keep capacity bounded away from zero. Capacity tending to one requires \(\coh\to1\).

\subsection{Fixed thresholds}
\begin{mainthm}[Small alphabets]\label{thm:small}
Fix \(0<t<1\). Uniformly for \(1\le M\le n^n\),
\begin{equation}\label{eq:sharp}
 \ln P_M(t)=\ln M-\tfrac54 nL-\tfrac12 n\ln L+O_t(n).
\end{equation}
The estimate holds also for the corresponding supremum under any of the input laws \eqref{eq:actual}, uniformly in the input.
\end{mainthm}

\begin{mainthm}[Bounds for the covering exponent]\label{thm:exponent}
Set \(R_n=(\ln M)/(nL)\), \(E_n=-\ln P_M(t)/(nL)\) and \(x_+=\max(x,0)\). If \(R_n\to R\ge1\), then for each fixed \(t\in(0,1)\),
\begin{equation}\label{eq:sandwich}
 \frac{(7/4-R)_+}{3}\ \le\ \liminf E_n\ \le\ \limsup E_n\
 \le\ \frac{(9/4-R)_+}{5}.
\end{equation}
\end{mainthm}
Thus \(P_M(t)\le n^{-\Omega(n)}\) for every fixed limiting rate below \(7/4\), using Theorem~\ref{thm:small} below rate one. At \(7/4\) the \emph{lower bound} on the exponent becomes zero. For \(7/4\le R<9/4\) the bounds leave the exponent undetermined. At \(R=9/4\) the exponent tends to zero. The proof uses a sufficient event of vanishing probability. Section~\ref{sec:mix} checks what this event achieves when failure also consumes a message.

\begin{center}
\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=8.3cm,y=12.4cm,font=\sffamily\small]
 \fill[pale] (0,.25)--(.75,0)--(1.25,0)--cycle;
 \foreach \x in {0,.25,.5,.75,1,1.25}
   \draw[rulegray,thin] (\x,0)--(\x,.25);
 \foreach \y/\tick in {0/0,.05/0.05,.1/0.10,.15/0.15,.2/0.20,.25/0.25}{
   \draw[rulegray,thin] (0,\y)--(1.25,\y);
   \node[left=4pt,slate] at (0,\y) {\tick};}
 \foreach \x/\tick in {0/1,.25/{5/4},.5/{3/2},.75/{7/4},1/2,1.25/{9/4}}
   \node[below=3pt,slate] at (\x,0) {\(\tick\)};
 \draw[blue,line width=1.25pt] (0,.25)--(1.25,0);
 \draw[sea,line width=1.25pt,densely dashed] (0,.25)--(.75,0)--(1.25,0);
 \node[anchor=west,blue,fill=white,inner sep=2pt] at (.55,.196) {Upper bound from a construction};
 \node[anchor=west,sea,fill=white,inner sep=2pt] at (.014,.041) {Lower bound for all maps};
 \node[anchor=west,ink] at (1.27,0) {\(R\)};
 \node[anchor=west,ink] at (-.01,.275) {Covering exponent};
 \foreach \x/\y in {0/.25,.75/0,1.25/0}\fill[ink] (\x,\y) circle[radius=1.7pt];
\end{tikzpicture}
\par\smallskip
\begin{minipage}{.94\linewidth}\small
\figlabel{Figure 1.} Bounds in \eqref{eq:sandwich}. Shading marks the gap between the bounds. At \(R=1\) they meet at \(1/4\). For \(0\le R<1\) the exponent equals \(5/4-R\).
\end{minipage}
\end{minipage}
\end{center}

\subsection{A decreasing threshold}
\begin{mainthm}[Capacity decay]\label{thm:decay}
Fix \(1\le R_0<5/4\). There are constants \(a_1,c_1>0\) such that, for all sufficiently large \(n\),
\begin{align}
 P_M(e^{-a_1\sqrt n\,L}) &\le e^{-c_1 n}
      &&(1\le M\le n^{R_0 n}),\label{eq:lowhit}\\
 P_{n^n}(e^{-a_2\sqrt n\,L}) &\longrightarrow1
      &&(\text{each fixed }a_2>3\pi/4).\label{eq:highhit}
\end{align}
Consequently, uniformly over \(n^n\le M\le n^{R_0 n}\),
\begin{equation}\label{eq:decay}
 -\ln\coh_M^*=\Theta_{R_0}(\sqrt n\,L),\qquad
 -\ln Q_M^*=\Theta_{R_0}(\sqrt n\,L).
\end{equation}
\end{mainthm}
The constant \(3\pi/4\) comes from one specified choice of addresses. The theorem leaves the optimal constant open and excludes \(R_0=5/4\). Its proof uses a separate estimate at moment order \(K\sqrt n\). Fixed-threshold probabilities alone do not give \eqref{eq:decay}.

\section{Explicit physical maps}\label{sec:construct}
\subsection{One selected edge}
A site with \(|h_i|\) near zero has nearly equal amplitudes for its two signs. In the completion basis of Section~\ref{sec:model}, flip sign \(i\) in a positive row string to obtain a negative row string. This is a permutation between the physical supports, including the corresponding vertical completions. For fixed remaining signs the two amplitudes at \(i\) contribute \(\sqrt{1-h_i^2}=v_i\). The squared weights of the other signs sum to one. Thus an address word \(I=(i_1,\ldots,i_n)\in[n]^n\) gives an orthogonal map \(U_I\) with
\begin{equation}\label{eq:word}
 g_{U_I}(z)=\prod_{\ell=1}^n v_{\ell,i_\ell}.
\end{equation}
For \(t=e^{-a}\) choose \(0<\kappa<1/4\) with \(\kappa^2\le a\).
In each row require that the designated site is the unique site with \(|h|\le\kappa/\sqrt n\).
On this event \eqref{eq:word} is at least \(t\), since
\(\ln\sqrt{1-x^2}\ge-x^2\) for \(|x|\le1/2\). The events for distinct words are disjoint. With \(q_n=\prb{|h|\le\kappa/\sqrt n}\), \eqref{eq:density} gives
\begin{equation}\label{eq:one}
 q_n\sim\frac{2\kappa n^{-5/4}}{\sqrt{3\pi L}},
 \qquad P_M(t)\ge M\big[q_n(1-q_n)^{n-1}\big]^n
 \quad(1\le M\le n^n).
\end{equation}
Indeed any \(M\) words suffice. As \(nq_n=o(1)\), the logarithm of the right-hand side gives the lower estimate in \eqref{eq:sharp}. With all \(n\) choices in one row, the probability of the single-row certificate is \(\Theta_t(n^{-1/4}L^{-1/2})\). The power \(5/4\) for a prescribed address combines the density factor \(n^{-3/4}\) with the window width of order \(n^{-1/2}\).

\subsection{Two selected edges and one signed angle}\label{sec:two}
Reduce \(\kappa\) further as needed. In each of two disjoint segments of lengths \(\lfloor n/2\rfloor\) and \(\lfloor n/3\rfloor\), take the first site satisfying \(|h|\le\kappa n^{-1/4}\). Designate the sites locally by \(1,2\). Each segment has expected hit count \(\Theta_\kappa(L^{-1/2})\). The probability of finding both sites is \(\Theta_\kappa(1/L)\). Write
\(u_i=\tanh(rz_i/2)\). Round \(u_1\) toward zero in steps \(\kappa n^{-1/2}\) to obtain \(\widehat u_1\).
Since \(|u_1|\le |h_1|\), the pair of addresses and the signed rounded value use at most
\begin{equation}\label{eq:twocost}
 n^2(2\lfloor n^{1/4}\rfloor+1)\le C n^{9/4}
\end{equation}
choices per successful row.

Fix the remaining physical signs and denote their product by \(\sigma\). On the two selected sites of product \(\ell\) use the normalized Walsh basis given by \(1,s_2\). Factoring out the common amplitude of the other sites gives columns \(p_\sigma,p_{-\sigma}\), where
\begin{equation}\label{eq:angle}
 p_\ell=\frac{(1+\ell u_1u_2,\ u_2+\ell u_1)^{\mathsf T}}
               {\sqrt{(1+u_1^2)(1+u_2^2)}},\qquad
 \|p_\ell\|^2=1+\ell h_1h_2 .
\end{equation}
This follows from \(\sqrt{1+s h_i}=(1+s u_i)/\sqrt{1+u_i^2}\).
Use the plane rotation of angle \(-2\sigma\widehat u_1\) between the two Walsh bases. Its control is a physical register at the receiver, so no additional classical signs are needed.

For \(F(x,y)=\arctan((y+x)/(1+xy))\), the derivative at \(x=0\) is \((1-y^2)/(1+y^2)\). The third derivative in \(x\) is bounded on a fixed neighborhood of the origin. Subtracting the two Taylor expansions there shows that the uncorrected direction difference is
\[
 F(\sigma u_1,u_2)-F(-\sigma u_1,u_2)
   =2\sigma u_1+O(|u_1|^3+|u_1||u_2|^2).
\]
After rotation the angular error is \(O(\kappa n^{-1/2})\) and the norm difference is \(O(\kappa^2 n^{-1/2})\). The two squared norms sum to two. Hence the overlap is one minus half the squared distance and is at least \(1-C\kappa^2/n\). Averaging over the remaining signs retains this bound. Choose \(\kappa\) small enough that each successful row contributes at least \(t^{1/n}\) for all large \(n\).

\subsection{Combining the rows}\label{sec:mix}
For \(R>1\), choose a fixed fraction \(f\in[0,1]\) with \(1+5f/4<R\). Use two addresses on \(\lfloor fn\rfloor\) rows and all single-address choices on the others. The family of all combinations fits into \(M\) maps for large \(n\). By independence under the reference law,
\begin{equation}\label{eq:construct}
 P_M(t)\ge (c_t/L)^{\lfloor fn\rfloor}
       (c_t n^{-1/4}/\sqrt L)^{n-\lfloor fn\rfloor}
\end{equation}
for a constant \(c_t>0\). Taking \(f\) up to \(\min(1,4(R-1)/5)\) from below gives the upper bound on \(\limsup E_n\) in \eqref{eq:sandwich}. At \(R=1\), \(\min(M,n^n)\) words in \eqref{eq:one} suffice even for rates approaching one from below. The certificate events in both constructions use only magnitudes. Their probabilities therefore agree under the reference and physical laws, although the reported angle is signed.

\lead{The difference between zero exponent and positive mass.}
Take the two-address encoder on every row. Send the success word only on the event \(H\) that all rows find both sites, and reserve a paid failure word otherwise. The resulting alphabet has rate \(9/4\) if all address and angle combinations are provided. Here \(\Prob(H)=\exp(-n\ln L+O_t(n))\). The coherence of this particular encoder obeys
\begin{equation}\label{eq:failure}
 \coh\le\coh_{\rm bare}+2\Prob(H),\qquad
 \coh_{\rm bare}\le[1-(1-c^2)^n]^{n/2}\le n^{-n/4},
\end{equation}
where the subscript denotes the channel without a label. Indeed the sum of the trace norms of the success blocks is at most \(\Prob(H)\). The failure block equals the unlabelled average minus the sum of the success blocks.

For the second bound, \(\E\ket{\phi}\bra{\phi}=\bigotimes_i(I+cX_i)/2\), where \(X_i\) is Pauli \(X\) on site \(i\). In the \(X\) basis parity exchanges \(x\) and \(-x\). On their span, the row cross operator has a single singular value \(|p_c(x)-p_c(-x)|\), where \(p_c\) is the product sign law of mean \(c\). Summing once per pair gives the total variation distance between \(p_c\) and \(p_{-c}\). Cauchy--Schwarz bounds this by \(\sqrt{1-(1-c^2)^n}\) since their root fidelity is \((1-c^2)^{n/2}\). Take the product over rows and use \(nc^2=n^{-1/2}\).

By \eqref{eq:cap}, even optimal decoding on the failure branch leaves the capacity of this encoder tending to zero. The event \(H\) is a sufficient condition for a hit. Other records can hit one of the same maps, and the communication budget places no two-address support restriction on a general family. The behavior of the optimal \(P_M(t)\) at rate \(9/4\) beyond the leading exponent remains open.

\section{From row moments to a block converse}\label{sec:block}
A contraction on one row leaves an operator on all the other rows. We first state the estimates for this operator, then use them for the whole block. Sections~\ref{sec:counts}--\ref{sec:layers} prove the estimates.

\subsection{Three estimates for a row}\label{sec:row}
In the joint \(X\) basis of a row let \(J(w)\) be the projection onto
\(\{x\in\{\pm1\}^n:|\sum_i x_i|\le w\}\). It commutes with \(\Pi_\pm\) because the row parity operator sends \(x\) to \(-x\). Define
\begin{equation}\label{eq:cut}
 w_0=3\sqrt n\,L,\qquad w_1=3n^{3/4}\sqrt L,\qquad
 \T^{(j)}_z W=(\bra{J(w_j)\psi_-}\otimes I)W(\ket{J(w_j)\psi_+}\otimes I).
\end{equation}
Here \(z\) denotes one row. The complex matrix \(W\) acts from the positive row space tensored with an input auxiliary space to the negative row space tensored with an output auxiliary space. The two auxiliary dimensions agree and can be arbitrarily large. Write \(X\poly Y\) if \(X\le C L^C Y\). Constants can depend on fixed parameters but are uniform in the auxiliary dimension, the ranks and the matrix.

\begin{lemma}[Row moments]\label{lem:moments}
There is an event \(\G\) of probability at least \(1-n^{-10}\) such that, at \(p=n\),
\begin{align}
 \int_{\G}\|\T^{(0)}_z W\|_p^p\dd\mu^n
   &\le C n^{-5/4}L^{-1/2}\frac{\|W\|_p^p}{d},\label{eq:row1}\\
 \int_{\G\cap\{\min_i|h_i|\ge n^{-u}\}}\|\T^{(0)}_z W\|_p^p\dd\mu^n
   &\poly n^{-7/4+2(u-1/4)}\frac{\|W\|_p^p}{d}
   \qquad(1/4\le u<1/2).\label{eq:row2}
\end{align}
The parameter \(u\) is fixed. For any fixed small \(\beta,\gamma>0\), there is an event \(\G_\beta\) determined by magnitudes, of probability at least \(1-\beta\). For a sufficiently large fixed \(K=K(\beta,\gamma)\), at \(p=K\sqrt n\),
\begin{equation}\label{eq:row3}
 \int_{\G_\beta}\|\T^{(1)}_z W\|_p^p\dd\mu^n
 \le n^{-5/4+\gamma+o(1)}\frac{\|W\|_p^p}{d}.
\end{equation}
Both events impose \(\sum_i v_i\le\sqrt n L\). All integrals use the original measure of the event.
\end{lemma}
In the state \(\phi\), the \(X\) signs are independent with means \(v_i\). The bound on their total mean, Hoeffding's inequality and commutation with parity imply, for some absolute \(c_*>0\),
\begin{equation}\label{eq:tails}
 \|(I-J(w_0))\psi_\pm\|\le C e^{-c_*L^2},\qquad
 \|(I-J(w_1))\psi_\pm\|\le C e^{-c_*\sqrt n\,L}.
\end{equation}
The events and projections serve only in the proof. The first moment estimate preserves the precise logarithmic factor. The second improves the power of \(n\) on rows without very small magnitudes. The third reduces the price of Markov's inequality at a decreasing threshold.

\subsection{Integrating the remaining operator}\label{sec:integrate}
Fix one map of operator norm at most one. Fix the set of exceptional rows and their records. Contract those rows with their exact columns. Each step increases the operator norm by a factor at most \(\|\psi_+\|\|\psi_-\|\le1\). With \(k\) rows left, the resulting matrix \(W\) has \(\|W\|_p^p\le d^k\). In each remaining row replace both columns by their projections. Telescoping the change in the final scalar costs at most \(Cn\) times the corresponding tail in \eqref{eq:tails}, since other row factors have norm product at most one.

Suppose row \(\ell\) is integrated over \(D_\ell\) with bound \(\alpha_\ell\|\cdot\|_p^p/d\) from Lemma~\ref{lem:moments}. Integrating the last contraction first and repeating gives
\begin{equation}\label{eq:fubini}
 \int_{\prod_{\ell=1}^k D_\ell}
   \big|\T^{(j)}_{z_k}\cdots\T^{(j)}_{z_1}W\big|^p
   \prod_{\ell=1}^k\dd\mu^n(z_\ell)
 \le \frac{\|W\|_p^p}{d^k}\prod_{\ell=1}^k\alpha_\ell
 \le\prod_{\ell=1}^k\alpha_\ell .
\end{equation}
This is a bound for one arbitrary joint operator. The receiver has no obligation to process the rows in this order.

\lead{Proof of Theorem~\ref{thm:small}.}
Take \(j=0\) and \(p=n\). For fixed \(t=e^{-a}\), the scalar error is \(o(t/p)\). Sum over exceptional sets and take the union over the \(M\) maps. By Markov's inequality, \eqref{eq:row1} and \eqref{eq:fubini},
\begin{equation}\label{eq:allM}
 P_M(t)\le M e^{an+o(1)}\big(Cn^{-5/4}L^{-1/2}+n^{-10}\big)^n .
\end{equation}
The term \(n^{-10}\) pays for the original mass of one exceptional row. Taking logarithms, then using \eqref{eq:one} and \eqref{eq:compare}, proves the claim under both laws.\hfill\(\square\)

\subsection{Stratifying by the smallest magnitude}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:exponent}]
On each good row define
\[
 x=\left(\min\left\{\tfrac12,-\frac{\ln(\min_i|h_i|)}{L}\right\}-\tfrac14\right)_+ .
\]
Use \(x=1/4\) at a zero minimum. Divide \([0,1/4]\) into \(N\) intervals of width \(\delta=1/(4N)\). Denote the left endpoint of the assigned interval by \(x_0\), including \(1/4\) in the last interval. By \eqref{eq:small} and the union bound, its probability is at most \(n^{-x_0+o(1)}\). For \(x_0=0\) use the bound one. Except in the last interval, apply \eqref{eq:row2} with \(u=1/4+x_0+\delta\). In the last interval use \eqref{eq:row1}. In both cases we may take
\[
 \alpha_\ell\le n^{-7/4+2x_0+2\delta+o(1)} .
\]
Give each exceptional row a separate category with \(x_0=1/4\). Its mass \(n^{-10}\) or less, paid after exact contraction, suffices for either bound.

For a fixed sequence of categories, let \(\bar x\) be the mean of the left endpoints. One bound on the probability of a hit in this sequence is the mass of the sequence itself, at most \(n^{-n(\bar x-o(1))}\). A second follows from \eqref{eq:fubini} and the union over maps. It is at most \(n^{-n(7/4-R_n-2\bar x-2\delta-o(1))}\). The latter integral already includes the category probabilities, so we take the smaller bound. There are at most \((N+1)^n\) sequences. Letting first \(n\) and then \(N\) tend to infinity gives
\begin{equation}\label{eq:profile}
 \liminf E_n\ge
 \min_{0\le x\le1/4}\max\{x,7/4-R-2x\}
 =\max\{0,5/4-R,(7/4-R)/3\}.
\end{equation}
For \(R\ge1\) this gives the lower bound in \eqref{eq:sandwich}. Section~\ref{sec:mix} supplies the other direction.
\end{proof}
\section{Capacity at a decreasing threshold}\label{sec:capacity}
\begin{proof}[Proof of Theorem~\ref{thm:decay}]
Choose small \(\delta,\gamma>0\) such that \(R_0<(1-\delta)(5/4-\gamma)\). Fix \(0<\beta<\delta\), then choose \(K\) as in \eqref{eq:row3}. Finally choose \(0<a_1<c_*\) so that
\[
 R_0-(1-\delta)(5/4-\gamma)+Ka_1<0 .
\]
The probability of more than \(\delta n\) exceptional rows is at most \(e^{-c' n}\) for some \(c'>0\). This event is common to the entire family. We pay its probability once. Otherwise apply \eqref{eq:fubini} with \(j=1\), \(p=K\sqrt n\) and \(k\ge(1-\delta)n\). At \(t=e^{-a_1\sqrt n L}\), the projection error from \eqref{eq:tails} is \(o(t/p)\). Summing over at most \(2^n\) choices of exceptional rows, then taking the union over the maps on this part only, gives
\begin{equation}\label{eq:choose}
 P_M(t)\le e^{-c'n}+
 \exp\!\left(\left[R_0-(1-\delta)(5/4-\gamma)+Ka_1+o(1)\right]nL\right).
\end{equation}
This proves \eqref{eq:lowhit}. Under the physical law the first probability is unchanged because the exceptional event uses only magnitudes. On the rest one can multiply the second term by \(2^n\) using \eqref{eq:actual}. It remains negligible.

\lead{An address word for every record.}
In each row let \(m_n=\min_i|h_i|\). Pick its first minimizing address and send the resulting word \(I(z)\in[n]^n\). Put
\[
 d_n=n^{-1/4}\sqrt L,\qquad Y_n=(m_n\wedge(1/2))/d_n,\qquad
 \lambda_*=\frac{2}{\sqrt{3\pi}} .
\]
For fixed \(x>0\), \eqref{eq:density} gives \(n\prb{|h|\le d_n x}\to\lambda_* x\). Thus \(Y_n\) converges in distribution to an exponential variable of rate \(\lambda_*\). The bound \(\prb{Y_n>x}\le e^{-c_0 x}\) for \(x\ge0\) follows from \eqref{eq:small} up to the cutoff and the zero tail afterwards, for an absolute \(c_0>0\). In particular the second and fourth moments converge. With probability tending to one all row minima are at most \(1/2\), by the same small-ball bound and a union bound.

By \eqref{eq:word}, the expansion \(-\ln\sqrt{1-y^2}=y^2/2+O(y^4)\) and \(n d_n^2=\sqrt n L\),
\begin{equation}\label{eq:typ}
 \frac{-\ln g_{U_{I(z)}}(z)}{\sqrt n L}
 =\frac1{2n}\sum_{\ell=1}^n Y_{n,\ell}^2+o_{\Prob}(1)
 \ \xrightarrow{\ \Prob\ }\ \lambda_*^{-2}=\frac{3\pi}{4}.
\end{equation}
The fourth-order remainder on the truncated variables has expectation \(O(d_n^2)\) after scaling. The variance of the mean of their squares is \(O(1/n)\). This proves \eqref{eq:highhit} under both laws since the selected score depends only on magnitudes.

\lead{The endpoint budget.}
The selected scores are nonnegative on every record. The receiver applies the selected permutation and discards the common auxiliary register as in Lemma~\ref{lem:convert}. The \(n^n\) words cover every possible output of the encoder, with no failure word. For any \(a_2>3\pi/4\),
\[
 \coh_{n^n}^*\ge\E g_{U_{I(z)}}\ge(1-o(1))e^{-a_2\sqrt n L}.
\]
In the opposite direction \eqref{eq:convert} and \eqref{eq:lowhit} give
\(\coh_M^*\le e^{-a_1\sqrt n L}+e^{-c_1 n}\).
Use monotonicity in \(M\) and \eqref{eq:cap}, with
\(1-h_2((1-x)/2)\ge x^2/(2\ln 2)\) and \(h_2(x/2)\le Cx\ln(e/x)\) for \(0<x\le1\). This proves both estimates in \eqref{eq:decay} throughout the stated interval.
\end{proof}
\section{Columns that nearly align}\label{sec:counts}
We now prove Lemma~\ref{lem:moments}. Singular vectors of the contracted matrix will provide two families of columns that nearly align under a fixed unitary. We first bound their mean cross operator. The proof separates entries according to the set of physical signs on which the row strings differ.

\subsection{Bins and counts}
Separate the two signs of \(h\). In each bin \(\alpha\) use bounds \(|h|\ge l_\alpha\), \(v\le u_\alpha\) and probability at most \(p_\alpha\). To define \(\G\), use the following table, with a large absolute \(C_0\).
\begin{equation}\label{eq:bins}
\begin{array}{@{}lcccc@{}}
 \toprule
 \text{range} & b_\alpha & l_\alpha & u_\alpha & p_\alpha\\
 \midrule
 |h|<n^{-1/2} & 1/2&0&1&C_0c n^{-1/2}/\sqrt L\\
 n^{-1/2}\le |h|\le1/2 & -\ln l_\alpha/L &\text{left endpoint}&1&C_0c l_\alpha/\sqrt L\\
 |h|>1/2 &0&1/2&\text{upper bound on }v&\min(1,C_0c/u_\alpha)\\
 \bottomrule
\end{array}
\end{equation}
In the middle range double the left endpoint at each step. In the last range group \(v\le c\) together with upper bound \(c\), and double endpoints starting at \(c\) for \(v>c\). Truncate the final intervals and assign each endpoint just once. The probability bounds follow from \eqref{eq:small} and Markov's inequality. There are \(O(L)\) bins.

Let \(N_\alpha=N_*\) for \(b_\alpha>3/8\), and \(N_\alpha=\lceil C_1(np_\alpha+L^2)\rceil\) otherwise. The event \(\G\) requires that each bin count is at most \(N_\alpha\) and \(\sum_i v_i\le\sqrt n L\). The bins with \(b_\alpha>3/8\) have expected count \(O(n^{-1/8})\). A fixed large \(N_*\) makes the probability of exceeding it \(O(n^{-13})\) per bin, by the binomial factorial moments. The other counts obey the same estimate by a binomial tail bound. The remaining condition follows with the required probability from \(\E e^{\sum_i v_i}\le e^{(e-1)nc}\). Thus \(\Prob(\G^c)\le n^{-10}\).

For \(b\ge0\) write \(w(b)=\min(1/2+2b,3/4+b)\). Direct substitution gives, with \(b=b_\alpha\),
\begin{equation}\label{eq:binbounds}
 \begin{aligned}
 u_\alpha^2p_\alpha N_\alpha&\poly n^{-w(b)},&
 u_\alpha N_\alpha&\poly n^{(1/4-b)_+},\\
 S_0:=\sum_\alpha u_\alpha^2p_\alpha N_\alpha&\poly n^{-1/2},&
 S_2:=\sum_{l_\alpha>0}\frac{u_\alpha^2p_\alpha N_\alpha}{l_\alpha^2}
     &\poly n^{-1/4}.
 \end{aligned}
\end{equation}
Indeed \(w(b)-2b\ge1/4\) on \([0,1/2]\). For the first line of \eqref{eq:bins} we always use a direct estimate without division by \(l_\alpha\).

\lead{The event for the smaller moment.}
For \(\G_\beta\), start the middle range at \(d_\beta=b_\beta n^{-1/4}\sqrt L\), with \(b_\beta>0\) small, and require all magnitudes to exceed or equal \(d_\beta\). Use the ceiling bound on every count, combining the two signs of each bin for counting and increasing \(C_1\) accordingly. Keep the signed bins for integration. Require
\[
 \sum_i v_i\le \sqrt n L,\qquad
 \sum_i v_i/|h_i|^2\le K_\beta\sqrt n/L .
\]
The probability of violating the minimum is at most \(C b_\beta\). By \eqref{eq:density}, the expectation of the second sum with each summand restricted to \(|h_i|\ge d_\beta\) is at most
\(Cnc(1+1/(d_\beta\sqrt L))\). Markov's inequality with large \(K_\beta\) gives \(\Prob(\G_\beta^c)\le\beta\). Every condition uses only magnitudes. Here the first three bounds of \eqref{eq:binbounds} still hold. Now \(b\le1/4\) for large \(n\), so
\begin{equation}\label{eq:criticalbins}
 S_2\poly n^{-1/2},\qquad
 \sum_i u_{\alpha(i)}l_{\alpha(i)}^{-2}\le C_\beta\sqrt n/L
 \quad\text{on }\G_\beta ,
\end{equation}
where \(\alpha(i)\) denotes the observed bin. The pointwise sum uses the doubling intervals and the fact that replacing \(v\) by \(c\) for \(v\le c\) costs at most \(4nc\).

\subsection{A conditional Gram bound}
Let \(A_z,B_z\) have orthonormal columns in the two auxiliary spaces, with common count \(k_z\) depending measurably on the row. Use zero columns off the row event under consideration. Put
\[
 \begin{gathered}
 P_z=A_zA_z^\dagger,\quad Q_z=B_zB_z^\dagger,\quad
 R_z=B_zA_z^\dagger,\quad q=\E k_z,\\
 a_z=\psi_+\otimes A_z,\qquad b_z=\psi_-\otimes B_z,\qquad
 C_E=d\,\E[\id_E b_z a_z^\dagger].
 \end{gathered}
\]
For a fixed unitary \(V\) between the two row spaces with their auxiliaries suppose
\begin{equation}\label{eq:align}
 \|Va_z-b_z\|_F^2\le\eps k_z,\qquad
 \eps=\begin{cases}
 C_2(m+2)^2/n &\text{on }\G,\quad -1\le m\le\lceil20L\rceil,\\
 C_3 L/(K\sqrt n)&\text{on }\G_\beta .
 \end{cases}
\end{equation}
Here \(m\) is an integer and \(C_2,C_3\) are fixed. Section~\ref{sec:layers} constructs these columns.

A cylinder \(E\) fixes signed bins at a set \(T\) of at most three distinct sites. Let \(\pi_E=\prod_{i\in T}p_{\alpha(i)}\), \(l_T=\prod_{i\in T}l_{\alpha(i)}\), \(q_E=\E[\id_E k_z]\). For \(T=\varnothing\), take \(E=\Omega\), the entire row space of records. We claim
\begin{equation}\label{eq:gram}
 d\iint_{E^2}\|a_z^\dagger a_{z'}-b_z^\dagger b_{z'}\|_F^2
        \dd\mu^n(z)\dd\mu^n(z')\le C\eps\pi_E q_E .
\end{equation}
On a specified coordinate the integrated rank-one state has trace at most the bin probability. Independence and \eqref{eq:mu} therefore give
\begin{equation}\label{eq:cov}
 \E[\id_E\ket{\phi}\bra{\phi}]
 \preceq C\pi_E 2^{-n}\left(I_T\otimes\bigotimes_{i\notin T}(I+cX_i)\right).
\end{equation}
The constant absorbs \(2^{|T|}\). Arrange \(\id_E a_z,\id_E b_z\) as column operators \(\mathsf A,\mathsf B\) with the record and column index as domain variables, padding by zeros. For example \(\mathsf A\mathsf A^\dagger=\E[\id_E a_z a_z^\dagger]\). We use the Hilbert--Schmidt norm for their integral kernels.

Use \(J=J(w_0)\) for this Gram estimate in both cases of \eqref{eq:align}. Since \(P_z,Q_z\preceq I\), the projections of \eqref{eq:cov} onto parity and onto \(J\) imply
\(\|J\mathsf A\|_{\op}^2,\|J\mathsf B\|_{\op}^2\le C\pi_E/d\).
Indeed \(\prod_{i\notin T}(1+cx_i)\le\exp(c(w_0+3))=O(1)\) there. On a band \(J_j\) where \(j\sqrt n<|\sum_i x_i|\le(j+1)\sqrt n\), \(j=3L,3L+1,\ldots\), the same covariance bound and the column tails give
\[
 \|\mathsf A^\dagger J_j\mathsf A\|_F
 \le\|J_j\mathsf A\|_{\op}\|J_j\mathsf A\|_F
 \le C(\pi_Eq_E/d)^{1/2}
       \exp\!\left(Cc\sqrt n(j+1)-c'j^2\right)
\]
for a constant \(c'>0\). Here the second factor uses Hoeffding's inequality as in \eqref{eq:tails}. The estimate for \(\mathsf B\) is identical. The sum of the band factors is \(O(e^{-c''L^2})\). At the center, \eqref{eq:align} and \eqref{eq:tails} give \(\|VJ\mathsf A-J\mathsf B\|_F^2\le C\eps q_E\). Expand the difference of the two central Gram operators into two terms using this difference once in each, and add the tail bands. Squaring the result gives \eqref{eq:gram}.
\section{Estimates by sets of changed signs}\label{sec:kernel}
\subsection{A nonnegative kernel}
For two records define \(K_0=\langle\phi(z),\phi(z')\rangle\) and \(H_0=\langle\phi(z),Z^{\otimes n}\phi(z')\rangle\). The row inner products are \(K_0\pm H_0\). Multiplication of the one-site amplitudes gives
\begin{equation}\label{eq:kernels}
 \begin{aligned}
 K_0^2&=2^{-n}\prod_i(1+h_i h_i'+v_i v_i'),\\
 H_0^2&=2^{-n}\prod_i(1+h_i h_i'-v_i v_i'),&
 K_0H_0&=2^{-n}\prod_i(h_i+h_i').
 \end{aligned}
\end{equation}
With \(C=A_z^\dagger A_{z'}\) and \(D=B_z^\dagger B_{z'}\), the squared norm in \eqref{eq:gram} is
\[
 K_0^2\|C-D\|_F^2+H_0^2\|C+D\|_F^2
 +2K_0H_0\big(\tr P_zP_{z'}-\tr Q_zQ_{z'}\big).
\]
The one-site integral operator with kernel \(h+h'\) has norm \(\sqrt{1-\eta}\) on \(L^2(\mu)\) by orthogonality of \(1,h\). Apply the product operator entrywise to \(\id_E P_z,\id_E Q_z\). After multiplication by \(d\), the integral of the last term is bounded in absolute value by \(C e^{-n\eta/2}q_E\). This is negligible compared to \(\eps\pi_E q_E\), since \(\pi_E\) is bounded below by an inverse polynomial. The first two terms sum to at least \(2H_0^2(\tr P_zP_{z'}+\tr Q_zQ_{z'})\), by \(K_0\ge|H_0|\).

Every factor in the product for \(H_0^2\) is nonnegative by Cauchy--Schwarz. At a specified site in \(T\), the signs agree and the factor is at least \(2l_{\alpha(i)}^2\). Since traces of products of positive matrices are nonnegative, \eqref{eq:gram} yields, for \(D_z=P_z\) or \(Q_z\) and \(l_T>0\),
\begin{equation}\label{eq:nonnegative}
 \mathcal D_T(D,E):=
 \iint_{E^2}\prod_{i\notin T}(1+h_i h'_i-v_i v'_i)\tr D_zD_{z'}
 \le C\eps l_T^{-2}\pi_E q_E .
\end{equation}
Here and below double integrals use two independent copies of the reference law.

Let \(h_F=\prod_{j\in F}h_j\), \(v_S=\prod_{j\in S}v_j\). For a matrix function \(D_z\) introduce the squared coefficients
\begin{equation}\label{eq:coeff}
 D_T^k(D,E)=
 \sum_{\substack{S\subseteq T^c\\ |S|=k}}\ 
 \sum_{F\subseteq(T\cup S)^c}\|\E[\id_E v_Sh_FD_z]\|_F^2 .
\end{equation}
Expanding \eqref{eq:nonnegative} gives
\begin{equation}\label{eq:expand}
 D_T^0(D,E)\le\mathcal D_T(D,E)+\sum_{k\ {\rm odd}}D_T^k(D,E)
 \qquad(D=P,Q).
\end{equation}
For any \(\|D_z\|_F^2\le k_z\), including \(D=R\), there is also the direct bound \(D_T^0(D,E)\le\pi_E q_E\). Integrating over \(T\) first costs at most \(\pi_E q_E\) in squared \(L^2\) norm by Cauchy--Schwarz. On the other coordinates the products of \(1,h\) are orthogonal and have norms at most one. This bound includes \(l_T=0\).

\subsection{Two ways to bound higher coefficients}\label{sec:coeff}
For every fixed positive integer \(j\) and \(\|D_z\|_F^2\le k_z\),
\begin{equation}\label{eq:bessel}
 \sum_{k\ge j}D_T^k(D,E)\le C_j n^{-j/2}\pi_E q_E .
\end{equation}
After the same integration over \(T\), consider the adjoint map sending a square-summable matrix array to \(\sum_{S,F}v_Sh_F C_{S,F}\), \(|S|\ge j\). Expand \(v_i=c+(v_i-c)\). For \(a\) centered and \(b\) constant factors, fixing the centered set and \(F\) combines at most \(\binom nb\) terms. Each original coefficient occurs \(\binom{a+b}{a}\) times. The functions \(1,h,v-c\) are orthogonal, so the norm of this part of the map is at most
\[
 \eta^{a/2} c^b\sqrt{\binom nb\binom{a+b}{a}}.
\]
Using \(\sqrt\eta\le\sqrt c=n^{-3/8}\), \(\sqrt n\,c=n^{-1/4}\) and \(\binom{a+b}{a}\le2^{a+b}\), summation over \(a+b\ge j\) gives \(O_j(n^{-j/4})\). Squaring proves \eqref{eq:bessel}.

To exploit \eqref{eq:align}, for \(i\notin T\) write \(E_{i\alpha}=E\cap\{z_i\text{ in bin }\alpha\}\). For \(D=P,Q\),
\begin{equation}\label{eq:recur}
 \begin{aligned}
 D_T^1(D,E)&\le CL\sum_{i\notin T,\alpha}u_\alpha^2
       D_{T\cup\{i\}}^0(D,E_{i\alpha}),\\
 \sum_{i\notin T}q_{E_{i\alpha}}&\le N_\alpha q_E .
 \end{aligned}
\end{equation}
Split each coefficient by the bin at \(i\) and use Cauchy--Schwarz over the bins. After the sum over \(F\), the kernel is \(\prod_{j\notin T\cup\{i\}}(1+h_jh'_j)\ge0\), so that \(v_iv_i'\) can be replaced by \(u_\alpha^2\). The second inequality holds by counting sites on each record before taking the expectation. For \(D=R\), the first bound holds with the average of the \(P,Q\) bounds on the right, since
\[
 |\tr R_z^\dagger R_{z'}|\le
 \tfrac12(\tr P_zP_{z'}+\tr Q_zQ_{z'}).
\]
The same reasoning applies with any fixed two or three changed sites, at a cost of \(CL\) per site. Successive uses of the second inequality then leave a single factor \(q_E\). To retain logarithmic precision for one site, use the triangle inequality on the array indexed by \((i,F)\). This removes the factor \(CL\) in the first inequality if we sum the square roots of the bin contributions before squaring.

\subsection{The unrestricted estimate}
For \(|T|=2,3\) and \(l_T>0\), \eqref{eq:nonnegative}, \eqref{eq:expand} and \eqref{eq:bessel} give
\[
 D_T^0(D,E)\le\pi_E q_E\min\{1,C\eps l_T^{-2}+C n^{-1/2}\}
 \quad(D=P,Q).
\]
For \(|T|=1,2\) we can improve this to
\begin{equation}\label{eq:improve}
 D_T^0(D,E)\le\pi_E q_E\min\{1,C\eps l_T^{-2}+C L^C n^{-1}\}
 \quad(D=P,Q,\ l_T>0).
\end{equation}
Indeed, bound \(k\ge3\) in \eqref{eq:expand} by \eqref{eq:bessel}. For \(k=1\) use \eqref{eq:recur} and the previous display on the enlarged set. After division by \(\pi_E q_E\), bins with positive lower endpoint contribute at most
\(CL(\eps l_T^{-2} S_2+n^{-1/2}S_0)\).
The bins at zero contribute \(O(L n^{-5/4}/\sqrt L)\) by their fixed count and the direct bound. In view of \eqref{eq:binbounds}, the coefficient of \(\eps l_T^{-2}\) in \eqref{eq:improve} stays bounded. The proof also applies on \(\G_\beta\) with \eqref{eq:criticalbins}.

Label a block of \(C_\Omega\) by its positive input string \(s\) and the set \(S\) of signs changed in the negative output string. Its value is
\(\E[v_S\prod_{j\notin S}(1+s_jh_j)R_z]\).
Every \(S\) is odd. On the positive strings the characters avoiding a fixed nonempty \(S\) are orthonormal for the uniform law. Consequently, in the first case of \eqref{eq:align},
\begin{equation}\label{eq:direct}
 d^{-1}\|C_\Omega\|_F^2=\sum_{k\ {\rm odd}}D_\varnothing^k(R,\Omega)
 \le C(m+2)^2 n^{-5/4}L^{-1/2}q .
\end{equation}
To prove the inequality, the terms \(k\ge3\) cost \(O(n^{-3/2}q)\) by \eqref{eq:bessel}. For \(k=1\) use the square-root summation following \eqref{eq:recur}. When \(b\le3/8\), \eqref{eq:binbounds} and \eqref{eq:improve} give powers \(w(b)+1-2b\ge11/8\) and \(w(b)+1\ge3/2\). Both allow powers of \(L\) as losses. When \(b>3/8\) the count bound is fixed. The first range of \eqref{eq:bins} contributes \(O(n^{-5/4}q/\sqrt L)\) before taking square roots. For the other such bins the \(L^C n^{-1}\) term still has a power margin. The remaining square roots, after removing \(C\sqrt q\), sum to at most
\[
 \sum_{l}\sqrt{\frac{cl}{\sqrt L}\frac{\eps}{l^2}}
 \le C\sqrt{\frac{c\eps\sqrt n}{\sqrt L}},
\]
where the sum uses the doubling endpoints starting at \(n^{-1/2}\). Squaring and substituting \(\eps\) proves \eqref{eq:direct}.
\subsection{Separating the diagonal blocks}\label{sec:off}
We now work on either \(D_u=\G\cap\{\min_i|h_i|\ge n^{-u}\}\), for \(1/4\le u<1/2\), or \(\G_\beta\). All occupied bins have positive lower endpoint. On \(D_u\) their exponents satisfy \(b\le u+(\ln 2)/L\). First,
\begin{equation}\label{eq:multi}
 d^{-1}\|(C_\Omega)_{|S|\ge3}\|_F^2\poly q
 \begin{cases}
 n^{-7/4}&\text{on }D_u,\\
 n^{-2}&\text{on }\G_\beta .
 \end{cases}
\end{equation}
Indeed \(k\ge5\) costs \(O(n^{-5/2}q)\) by \eqref{eq:bessel}. For \(k=3\) use the three-site version of \eqref{eq:recur} and the bound preceding \eqref{eq:improve}. The cost is at most \(CL^C q(\eps S_2^3+n^{-1/2}S_0^3)\). Use \eqref{eq:binbounds} and \eqref{eq:criticalbins}, respectively.

Fix a site \(i\) and a signed bin \(\alpha\). In this and the next section put \(E=\{z_i\text{ in bin }\alpha\}\), \(b=b_\alpha\), \(l=l_\alpha\), \(p_0=p_\alpha\). On both sectors index the physical basis by the \(n-1\) remaining signs. The blocks for \(S=\{i\}\) form the diagonal of \(C_E\). Its off-diagonal part satisfies
\begin{equation}\label{eq:off}
 r_E:=d^{-1}\|(C_E)_{S\ne\{i\}}\|_F^2
 \le p_0 q_E
 \begin{cases}
 C L^C n^{-w(1/2-b)}&\text{on }D_u,\\
 C_\beta L^{C_4} n^{-1}l^{-2}&\text{on }\G_\beta .
 \end{cases}
\end{equation}
We detail the cases. The identity for \(C_\Omega\) in \eqref{eq:direct} applies to \(C_E\) after inserting \(\id_E\) into each coefficient.

\lead{A single change at \(j\ne i\).}
Separate the Walsh sets \(F\) according as they contain \(i\) or omit it. In the former sum the extra multiplier is \(h_i\), independent of the remaining Walsh index. In the nonnegative kernel estimate of \eqref{eq:recur}, its product with \(h_i'\) has modulus at most one. For \(D_u\), a bin at \(j\) with exponent \(x\) now gives, up to powers of \(L\), the decay exponent
\[
 w(x)+[1-2b-2x]_+\ \ge\ w(1/2-b).
\]
This follows from \eqref{eq:improve} for the pair \(i,j\) and the fact that \(w\) increases with slope at most two. For \(\G_\beta\), the same sum divided by \(p_0q_E\) is bounded up to powers of \(L\) by \(\eps l^{-2} S_2+n^{-1} S_0\), which suffices by \eqref{eq:criticalbins}.

\lead{At least three changes.}
If \(i\notin S\), again separate the two choices for \(i\) in \(F\) and use \eqref{eq:bessel} with \(j=3\) on the remaining sites, absorbing the extra factor \(h_i\) into \(D_z\) when present. If \(i\in S\), absorb \(v_i\) instead. For \(|S|\ge5\) use \(j=4\). In the case \(i\in S,\ |S|=3\), taking \(j=2\) suffices on \(\G_\beta\). On \(D_u\) group the other two sites by exponents \(x,y\) and use the three-site bound preceding \eqref{eq:improve}, together with the direct bound. The powers are at least
\[
 w(x)+w(y)+[1-2b-2x-2y]_+\ge w(1/2-b),
 \qquad w(x)+w(y)+1/2\ge3/2,
\]
using \(w(x)+w(y)\ge w(x+y)\). This proves \eqref{eq:off}.

\section{Spectral comparison of the two sectors}\label{sec:spectral}
The off-diagonal bound leaves the diagonal for each specified change. The more heavily weighted sector there depends on the parity of the remaining signs. We first show that a smoothed spectral sum has almost equal averages on those two parities.

\subsection{A weighted Walsh estimate}\label{sec:walsh}
For \(\lambda>0\), put \(f_\lambda(x)=x^2/(1+x/\lambda)\) for \(x\ge0\) and \(\F_\lambda(C)=\tr f_\lambda(|C|)\). Write \(N=n-1\). Let \(s\) be a uniform \(N\)-sign string, \(\sigma(s)=\prod_j s_j\), with expectation \(\E_s\).
\begin{lemma}\label{lem:walsh}
Suppose \(0\preceq T(z)\preceq p_0 I\) for \(p_0>0\) and \(\int\|T(z)\|_F^2\dd\mu^N(z)\le M_0\). Put
\(D_s=\int\prod_{j=1}^N(1+s_jh_j)T(z)\dd\mu^N(z)\).
For all sufficiently large \(n\) and \(\lambda\ge p_0 n^{-1/4}L^4\),
\begin{equation}\label{eq:walsh}
 \big|\E_s\,\sigma(s)\F_\lambda(D_s)\big|\le n^{-20}M_0 .
\end{equation}
\end{lemma}
\begin{proof}
In the orthonormal Walsh basis the multiplication operator \(\mathcal D\) by \(D_s\) has blocks \(\widehat D_{F\triangle G}=\int h_{F\triangle G}T\dd\mu^N\). With \(\tau=40L/n\), let \(W_\tau\) multiply block \(F\) by \(e^{\tau|F|}\). Set \(\mathcal D_\tau=W_\tau\mathcal D W_\tau^{-1}\). Then
\begin{equation}\label{eq:similar}
 I-2\mathcal D_\tau/p_0=
 \int\bigotimes_{i=1}^N
 \begin{pmatrix}1&e^{-\tau}h_i\\ e^\tau h_i&1\end{pmatrix}
 \otimes(I-2T/p_0)\dd\mu^N .
\end{equation}
Let \(\xi=\E(1-|h|)\in[\eta/2,\eta]\), \(H=\operatorname{diag}(-1,1)\), \(L_x=e^{xH/2}\), \(a=(1,\operatorname{sgn}h)^{\mathsf T}\), and \(w'=(1-\xi)\tau/\xi\). The one-site matrix in \eqref{eq:similar} equals \(A'B'^\dagger\), where
\[
 A'=[\sqrt{|h|}L_\tau a,\ \sqrt{1-|h|}L_{-w'}],\qquad
 B'=[\sqrt{|h|}L_{-\tau}a,\ \sqrt{1-|h|}L_{w'}].
\]
Symmetry gives
\(\E A'A'^\dagger=(1-\xi)e^{\tau H}+\xi e^{-w'H}\preceq(1+C\tau^2/\xi)I\).
The linear terms cancel, and \(w'=o(1)\). The same bound holds for \(B'\). Apply the integral Cauchy--Schwarz inequality to two test vectors using these factors and the contraction \(I-2T/p_0\). Independence yields
\[
 \|I-2\mathcal D_\tau/p_0\|_{\op}\le(1+C\tau^2/\xi)^N
 \le 1+C'N\tau^2/\xi .
\]
Thus \(\Re\mathcal D_\tau\succeq-Cp_0 N\tau^2 I/\xi\). Since
\(N\tau^2/\xi=O(n^{-1/4}L^{5/2})\), the real part of \(I+\mathcal D_\tau/\lambda\) is at least \(I/2\). In particular,
\begin{equation}\label{eq:inverse}
 \|(I+\mathcal D_\tau/\lambda)^{-1}\|_{\op}\le2 .
\end{equation}

Write \(\Pi_F^{\rm W}\) for a Walsh block projection and \(F_*=[N]\). Since \(e^{2\tau}(1-\eta)\le1\) for large \(n\), orthogonality and Bessel's inequality give
\[
 \|\Pi_{F_*}^{\rm W}\mathcal D_\tau\|_F^2
 =\|\mathcal D_\tau\Pi_\varnothing^{\rm W}\|_F^2
 =\sum_F e^{2\tau |F|}\|\widehat D_F\|_F^2\le M_0 .
\]
The \((F_*,\varnothing)\) block of the positive operator \(f_\lambda(\mathcal D)\) has trace \(\E_s\sigma(s)\F_\lambda(D_s)\). Similarity multiplies this block by \(e^{\tau N}\) and sends the whole operator to
\(\mathcal D_\tau(I+\mathcal D_\tau/\lambda)^{-1}\mathcal D_\tau\) by the rational identity. This use of similarity applies even though \(\mathcal D_\tau\) need not be self-adjoint. The two endpoint bounds and \eqref{eq:inverse} give absolute trace at most \(2M_0\) after multiplication. Now \(2e^{-\tau N}\le n^{-20}\).
\end{proof}
\subsection{The gap on the heavier sector}\label{sec:gap}
Return to \eqref{eq:off}. Let \(\theta\) be the sign of the bin at \(i\) and define
\[
 \begin{aligned}
 \mathcal E_s D&=\E\Big[\id_E\prod_{j\ne i}(1+s_jh_j)D_z\Big],\\
 A_s&=\mathcal E_s P,& H_s&=\mathcal E_s(|h_i|P),\\
 B_s&=\mathcal E_s Q,& K_s&=\mathcal E_s(|h_i|Q),\\
 J_s&=\mathcal E_s(v_i R),&
 F_E&=\E_s[\F_\lambda(A_s)+\F_\lambda(B_s)] .
 \end{aligned}
\]
Here \(A_s,B_s\) denote positive matrices on the auxiliary spaces, distinct from the column matrices \(A_z,B_z\). In this section \(J_s\) is a cross block, distinct from the cut in \eqref{eq:cut}. We have \(lA_s\preceq H_s\preceq A_s\preceq p_0 I\), and the corresponding bounds for \(K_s,B_s\). Integrating first over \(z_i\) gives the hypotheses of Lemma~\ref{lem:walsh} with \(M_0=p_0 q_E\) for both \(A_s,B_s\), by Cauchy--Schwarz.

Put \(X=\sqrt d\,\mathsf A\), \(Y=\sqrt d\,\mathsf B\) for the column operators restricted to \(E\). Thus \(C_E=YX^\dagger\) and \(\|Y-VX\|_F^2\le d\eps q_E\). In the two bases indexed by the remaining signs, the diagonal blocks of \(XX^\dagger,YY^\dagger,C_E\), respectively, are
\begin{equation}\label{eq:diag}
 A_s+\theta\sigma(s)H_s,\qquad B_s-\theta\sigma(s)K_s,\qquad J_s .
\end{equation}
Select the first sector when \(\theta\sigma(s)=1\) and the second when \(\theta\sigma(s)=-1\). Write \(D_+,D_-\) for the respective block projections.

On the first selected blocks let \(Z'\) be block diagonal with blocks \(A_s+H_s\) and zero elsewhere. Put \(D'=f'_\lambda(Z')\). The trace inequality for singular values and the scalar tangent inequality for the convex increasing \(f_\lambda\) give
\[
 \F_\lambda(C_E D_+)\ge
 \Re\tr D' V^\dagger C_E D_+-\tr\big(D'Z'-f_\lambda(Z')\big).
\]
Indeed the singular values of \(VD'\) are \(f'_\lambda\) of the eigenvalues of \(Z'\) in the same order. Replacing \(Y\) by \(VX\) in the pairing gives \(\tr D'Z'\) with error at most
\[
 \|Y-VX\|_F\sqrt{\tr (D')^2 XX^\dagger}
 \le C\sqrt{d\eps q_E\,\lambda\tr f_\lambda(Z')}.
\]
Here the trace under the square root uses only the selected diagonal blocks, and \(x f'_\lambda(x)^2\le4\lambda f_\lambda(x)\). Eigenvalue monotonicity and \(A_s+H_s\preceq2 A_s\) give \(\tr f_\lambda(Z')\le4d F_E\). It follows that
\begin{equation}\label{eq:heavy}
 \E_s\id_{\theta\sigma=1}\F_\lambda(A_s+H_s)
 \le d^{-1}\F_\lambda(C_E D_+)+C\sqrt{\eps q_E\lambda F_E}.
\end{equation}
Exchange the two sectors and use \(V^\dagger\) for the corresponding estimate on \(B_s+K_s\) with \(C_E^\dagger D_-\).

The function \(x\mapsto f_\lambda(\sqrt x)\) is increasing, concave and \(1\)-Lipschitz on \([0,\infty)\). Pinching \((C_E D_+)^\dagger C_E D_+\) to its diagonal string blocks can only increase its trace under this function. This follows by taking the diagonal in bases diagonalizing the pinched blocks and using scalar concavity. Inside the selected blocks, the extra positive terms from off-diagonal entries increase the trace by at most their own trace, by eigenvalue monotonicity and the Lipschitz bound. Therefore
\[
 d^{-1}\F_\lambda(C_E D_+)
 \le\E_s\id_{\theta\sigma=1}\F_\lambda(J_s)+r_E .
\]
For any unit vectors \(x,y\), the common integral representation gives
\begin{equation}\label{eq:pair}
 |y^\dagger J_s x|\le u_\alpha\sqrt{(x^\dagger A_s x)(y^\dagger B_s y)} .
\end{equation}
Use matched singular vectors, the arithmetic mean bound, \(f_\lambda(u_\alpha x)\le u_\alpha f_\lambda(x)\), and scalar Jensen in the two eigenbases. Summing gives
\[
 \F_\lambda(J_s)\le\tfrac12 u_\alpha\big[\F_\lambda(A_s)+\F_\lambda(B_s)\big].
\]
Add the two versions of \eqref{eq:heavy}. By \eqref{eq:walsh}, \(H_s\succeq l A_s,\ K_s\succeq l B_s\), and \(f_\lambda((1+l)x)\ge(1+l)f_\lambda(x)\), their left sides sum to at least
\((1+l)F_E/2-Cn^{-20}p_0 q_E\).
The right sides sum to at most \(u_\alpha F_E/2+2r_E+C\sqrt{\eps q_E\lambda F_E}\).
Since \(u_\alpha\le1\), absorbing the square-root term into the gap gives
\begin{equation}\label{eq:gap}
 F_E\le C\left(\frac{n^{-20}p_0 q_E}{l}+\frac{r_E}{l}
                     +\frac{\eps q_E\lambda}{l^2}\right).
\end{equation}
In particular the off-diagonal energy pays only one inverse power of \(l\).

\subsection{Controlling the rank at both ends}\label{sec:rank}
Let \(L_s,R'_s\) project onto eigenvalues at most \(\lambda\) of \(A_s,B_s\), respectively. Keep \(R'_sJ_s L_s\). For the singular vectors of this compression use \eqref{eq:pair}, now with the square function and \(x^2\le2f_\lambda(x)\) on the low spectrum. We obtain
\begin{equation}\label{eq:keep}
 \E_s\|R'_sJ_s L_s\|_F^2\le C u_\alpha^2 F_E .
\end{equation}
For projections \(T,P\) the integral representation gives
\(\|T J_s P\|_1\le u_\alpha\sqrt{\tr(PA_s)\tr(TB_s)}\).
Indeed the integrand is the product of the projected column matrices, with scalar bounded by \(u_\alpha\) times the common positive weight. Apply the Schatten product inequality and then integral Cauchy--Schwarz. For \(P=I-L_s\) we have
\[
 \tr(P A_s)\le2\F_\lambda(A_s)/\lambda,\qquad
 \rk P\le2\F_\lambda(A_s)/\lambda^2.
\]
Taking \(T=I\), using \(\E_s\tr B_s=q_E\) and including the adjoint estimate at the other end gives the first bound in
\begin{equation}\label{eq:rank}
 \E_s\|J_s-R'_sJ_sL_s\|_1
 \le C u_\alpha\min\left\{\sqrt{q_E F_E/\lambda},\ F_E/\lambda\right\}.
\end{equation}
For the second bound, take \(T\) to project onto the range of \(J_s P\). Now \(\rk T\le\rk P\) and splitting \(B_s\) at \(\lambda\) gives
\[
 \tr(T B_s)\le2\F_\lambda(B_s)/\lambda+\lambda\rk T .
\]
This uses only \(0\preceq T\preceq I\) and its rank. It allows \(T B_s\ne B_s T\). Substitute into the trace-norm estimate and apply the same argument to \(J_s^\dagger(I-R'_s)\). The triangle inequality gives \eqref{eq:rank}. The second estimate will be essential at \(p=K\sqrt n\).

\subsection{Summing the bins}\label{sec:sum}
For each site and bin, return the retained blocks to their positions in \(C_\Omega/d\). Together with the part in \eqref{eq:multi} they form \(G\). Call the discarded part \(H\). Thus
\begin{equation}\label{eq:split}
 \E b_z a_z^\dagger=G+H .
\end{equation}
For a fixed site and bin the scaled squared norm \(d\|\cdot\|_F^2\) of the retained part equals the left side of \eqref{eq:keep}, since there are \(d\) remaining strings. The trace norm of the discarded part equals the left side of \eqref{eq:rank}. Different sites for one change have disjoint matrix entries. Different bins at one site can overlap, at a cost of \(O(L)\) in the squared norm by Cauchy--Schwarz. For trace norms we simply sum.

\lead{Rows in \(D_u\).}
Choose \(g(b)=\min(1/4,1/2-b)\) and \(\lambda=p_0 n^{-g(b)}L^4\). Then \eqref{eq:off} and \eqref{eq:gap} give
\[
 F_E\poly p_0 q_E n^{-1+2b-g(b)},
\]
because \(l^{-1}\le2n^b\) and \(w(1/2-b)-b=1-2b+g(b)\). In the sum of \eqref{eq:keep}, use \eqref{eq:recur} for the counts and \eqref{eq:binbounds}. The exponent is
\(w(b)+1-2b+g(b)=7/4-2(b-1/4)_+\).
For the first bound in \eqref{eq:rank}, the cost per cylinder is at most \(CL^C u_\alpha q_E n^{-1/2+b}\). Sum using \(u_\alpha N_\alpha\poly n^{(1/4-b)_+}\) and \(b\le u+(\ln2)/L\). Including \eqref{eq:multi} gives
\begin{equation}\label{eq:fixedsplit}
 d\|G\|_F^2\poly q\,n^{-7/4+2(u-1/4)},\qquad
 \|H\|_1\poly q n^{-1/2+u}=o(q/L^2).
\end{equation}

\lead{Rows in \(\G_\beta\).}
Set \(\lambda=p_0 n^{-1/4}L^{C_5}\), where \(C_5>C_4+5\) and \(C_5\ge4\). Equations~\eqref{eq:off} and \eqref{eq:gap} give
\(F_E\poly p_0 q_E n^{-3/4}l^{-2}\),
since \(l^{-1}\le d_\beta^{-1}\) and \(\eps\lambda\poly p_0 n^{-3/4}\). Thus \eqref{eq:keep} summed using \(S_2\poly n^{-1/2}\) gives the claimed squared norm below. For the trace term keep the precise coefficient of \(\eps\). The second bound in \eqref{eq:rank} and \eqref{eq:gap} give, apart from \(o(q)\) from the \(n^{-20}\) term,
\[
 \|H\|_1\le
 C\big(\eps+C_\beta L^{C_4-C_5} n^{-3/4}d_\beta^{-1}\big)
 \sum_{i,\alpha}u_\alpha l_\alpha^{-2}q_{E_{i\alpha}}+o(q).
\]
Here \(E_{i\alpha}\) starts from the unrestricted cylinder. By \eqref{eq:criticalbins} the sum is at most \(C_\beta\sqrt n\,q/L\), after multiplying the pointwise bound by \(k_z\) and integrating. Consequently,
\begin{equation}\label{eq:critsplit}
 d\|G\|_F^2\poly q\,n^{-5/4},\qquad
 \|H\|_1\le(C'_\beta/K+o(1))q .
\end{equation}
The constant \(C'_\beta\) may depend on \(C_3\) but is independent of \(K\ge1\). The linear trace estimate retains this dependence on \(K\).
\section{From column estimates to Schatten moments}\label{sec:layers}
\begin{proof}[Proof of Lemma~\ref{lem:moments}]
Write \(W=V|W|\), extending \(V\) to a unitary between the two spaces. Choose an eigenbasis of \(|W|\) on the right and its image under \(V\) on the left, including the zero singular subspace. For each positive singular value \(x\) of \(\T_z^{(j)}W\) take paired unit right and left singular vectors \(a',b'\). Use the cut \(J=J(w_j)\) of the corresponding moment. Set
\[
 u'=J\psi_+\otimes a',\qquad w'=J\psi_-\otimes b'.
\]
In the chosen bases let the components be \(u'_i,w'_i\), and write
\begin{equation}\label{eq:layerdata}
 \begin{aligned}
 y_i&=s_i(W)/x,&
 \rho_i&=(|u'_i|^2+|w'_i|^2)/2,&
 \delta_i&=|u'_i-w'_i|^2/2,\\
 \Delta&=\sum_i\delta_i,&
 H_p&=\sum_i\rho_i y_i^p,&
 \beta_i&=(\rho_i-\delta_i)_+ .
 \end{aligned}
\end{equation}
The total squared norm of the two uncut columns is two, so \(\sum_i\rho_i\le1\). Also \(\delta_i\le2\rho_i\), and \(\Re\langle w',Wu'\rangle=x\) implies
\[
 \sum_i y_i(\rho_i-\delta_i)=1,\qquad
 \sum_i\beta_i\le1-\Delta/2,\qquad
 \|Vu'-w'\|^2=2\Delta .
\]

\lead{Large \(H_p\).}
If \(H_p>n^8\), then \(x^p\le n^{-8}\sum_i\rho_i s_i(W)^p\). Sum over all such contracted singular vectors and integrate. Their right and left projections are each bounded by the identity. On the row factor, \eqref{eq:cov} at \(E=\Omega\) gives projected covariance at most \(C e^{c w_j}I/d\) for either column. Hence this part contributes at most \(C n^{-8} e^{c w_j}\|W\|_p^p/d\). For \(j=0\) the exponential is bounded. For \(j=1\) it is \(e^{O(\sqrt L)}=n^{o(1)}\). We can therefore restrict to \(H_p\le n^8\).

\lead{Finding a layer when \(p=n\).}
We have
\[
 \sum_i\beta_i(y_i-e^{-1/p})_+
 \ge1-e^{-1/p}(1-\Delta/2)\ge c_2(1/p+\Delta)
\]
for some \(c_2>0\). The part where \(y_i>e^{20L/p}\) is at most \(n^8e^{-20L(p-1)/p}=o(1/p)\), since \(\beta_i\le\rho_i\). Divide the remaining logarithmic interval into steps of length \(1/p\). The remaining sum is at most
\[
 \frac{C}{p}\sum_{m=-1}^{\lceil20L\rceil}\ \sum_{y_i\ge e^{m/p}}\beta_i .
\]
This uses \(L/p=o(1)\) to bound each increase of the exponential by \(C/p\). Since \(\sum_{m\ge-1}(m+2)^{-2}<\infty\), some layer satisfies
\begin{equation}\label{eq:find}
 \sum_{y_i\ge e^{m/p}}\beta_i\ge\frac{c_3(1+p\Delta)}{(m+2)^2},
 \qquad \Delta\le C(m+2)^2/p .
\end{equation}
Take the first such \(m\), and put \(k=\lfloor p\ln x\rfloor\). Define
\[
 D_{km}=\id_{\{|W|\ge e^{(k+m)/p}\}},\qquad r_{km}=\rk D_{km}.
\]
The projection includes every index counted in \eqref{eq:find}. Restoring the real parts from their positive parts costs at most \(\Delta\) on the entire projection. Since \((m+2)^4/p=o(1)\) uniformly, and \eqref{eq:tails} bounds the cost of removing the row cut, we get
\begin{equation}\label{eq:overlap}
 \Re\langle\psi_-\otimes b',VD_{km}(\psi_+\otimes a')\rangle
 \ge c_4/(m+2)^2 .
\end{equation}

For each \((k,m)\) arrange all the selected \(a',b'\) as the columns of \(A_z,B_z\), using zero columns off the event being integrated. These are measurable choices. For example one may orthonormalize the projections of the standard basis in order on each right eigenspace, then take the matched left singular vectors. Equation~\eqref{eq:find}, the identity for \(2\Delta\) and the tails give \eqref{eq:align} for the original columns, for a fixed \(C_2\). Both the rank at each record and its mean \(q\) can vary from group to group.

\lead{Summing with the correct weights.}
Suppose \(\E b_z a_z^\dagger=G+H\), where \(d\|G\|_F^2\le\alpha_m q\) and \(\|H\|_1=o(q/L^2)\) uniformly in the group. Pair \eqref{eq:overlap} with these matrices, using \(\|VD_{km}\|_F=\sqrt{r_{km}}\) and \(\|VD_{km}\|_{\op}\le1\). Thus
\begin{equation}\label{eq:transfer}
 \frac{c_4 q}{(m+2)^2}\le\sqrt{r_{km}\alpha_m q/d}+\|H\|_1,
 \qquad q\le C(m+2)^4\alpha_m r_{km}/d .
\end{equation}
Within the group \(x^p\le e^{k+1}\), and
\begin{equation}\label{eq:sumrank}
 \sum_{k\in\mathbb Z}e^{k+1}r_{km}
 =\sum_{i:s_i(W)>0}\ \sum_{k\le p\ln s_i(W)-m}e^{k+1}
 \le C e^{-m}\|W\|_p^p .
\end{equation}
For \(\G\), set \(H=0\) and \(\alpha_m=C(m+2)^2n^{-5/4}L^{-1/2}\) by \eqref{eq:direct}. Summing \eqref{eq:transfer} with the weights in \eqref{eq:sumrank} proves \eqref{eq:row1}, since \(\sum_{m\ge-1}e^{-m}(m+2)^6<\infty\). For \(D_u\) use \eqref{eq:fixedsplit} in the same sum to get \eqref{eq:row2}.

\lead{A fixed overlap when \(p=K\sqrt n\).}
Here we use \(J(w_1)\) in the contraction. The Gram estimate \eqref{eq:gram} for the uncut columns used \(J(w_0)\) internally. Keeping these two widths separate controls both the block error and the Gram norm.
For \(H_p\le n^8\), Hölder's inequality gives
\[
 1\le\sum_i y_i\beta_i
 \le H_p^{1/p}\Big(\sum_i\beta_i\Big)^{1-1/p}
 \le n^{8/p}(1-\Delta/2)^{1-1/p}.
\]
It follows that \(\Delta\le C L/p\), with an absolute constant. The same upper tail \(y_i>e^{20L/p}\) contributes \(o(1/p)\) to the linear sum. Put \(a=e^{-\gamma L/p}\) and \(b=e^{20L/p}\). Since \(\sum_i\beta_i\le1\),
\[
 \sum_{a\le y_i\le b}\beta_i\ge\frac{1-a-o(1/p)}{b-a}
 =\frac{\gamma}{20+\gamma}+o(1).
\]
For \(k=\lfloor p\ln x\rfloor\) use the projection at \(e^{(k-\gamma L)/p}\). Restoring the real parts and removing the cut gives the analogue of \eqref{eq:overlap} with a positive \(c_\gamma\) in place of \(c_4/(m+2)^2\). The columns now satisfy the second case of \eqref{eq:align} with a fixed \(C_3\) independent of \(K\).

Choose \(K\) so large that \(C'_\beta/K<c_\gamma/4\) in \eqref{eq:critsplit}. The trace term is then absorbed as in \eqref{eq:transfer}. If \(r_k\) is the new rank, the column count satisfies \(q\poly n^{-5/4}r_k/d\). The calculation in \eqref{eq:sumrank} with the shift \(-\gamma L\) costs a factor \(e^{\gamma L}=n^\gamma\). The remaining powers of \(L\) contribute \(n^{o(1)}\). Including the large-\(H_p\) contribution proves \eqref{eq:row3}, completing the lemma.
\end{proof}
\section{A limitation of an unweighted estimate}\label{sec:counter}
The use of the physical columns in the preceding estimates matters. We give a permutation within three physical rows for which an elimination identity is valid but a proposed uniform square-sum bound fails.

Fix a site \(i\) in the first row with \(0<h_i<1\). Label both sectors by the remaining \(N=n-1\) signs \(s\). Put \(\sigma(s)=\prod_{j\ne i}s_j\) and
\[
 x_s=\prod_{j\ne i}\sqrt{(1+s_jh_j)/2},\qquad
 \rho=\sqrt{(1-h_i)/(1+h_i)} .
\]
The two row columns have components \(x_s\sqrt{1\pm\sigma(s)h_i}\). Write a real orthogonal operator in blocks \(V_{u,s}\) with output index \(u\) and input index \(s\), and set \(D_s=V_{s,s}\). The block spaces come from other physical rows. For any auxiliary columns \(A',B'\), write
\[
 e=V(\psi_+\otimes A')-\psi_-\otimes B',\qquad
 e'=V^\dagger(\psi_-\otimes B')-\psi_+\otimes A'.
\]
Renumber the remaining signs from \(1\) to \(N\). For \(\sigma(s)=1\) let \(t=s^j\) be the neighbor obtained by flipping sign \(j\). The backward equation at \(s\) fixes the input column \(s\), and the forward equation at \(t\) fixes the output row \(t\). They give
\begin{align*}
 A'&=\rho D_s^\dagger B'+F_s,&
 F_s&=\frac{\sum_{u\ne s}V_{u,s}^\dagger x_u\sqrt{1-\sigma(u)h_i}\,B'-e'_s}
                {x_s\sqrt{1+h_i}},\\
 B'&=\rho D_t A'+G_t,&
 G_t&=\frac{\sum_{u\ne t}V_{t,u}x_u\sqrt{1+\sigma(u)h_i}\,A'-e_t}
                {x_t\sqrt{1+h_i}} .
\end{align*}
Since \(\|D_s\|_{\op}\le1\), elimination is valid and gives
\begin{equation}\label{eq:eliminate}
 A'=L_{s,j}(F_s+\rho D_s^\dagger G_t),\qquad
 L_{s,j}=(I-\rho^2D_s^\dagger D_{s^j})^{-1},\qquad
 \|L_{s,j}\|_{\op}\le(1-\rho^2)^{-1}.
\end{equation}
For a fixed input column \(s\), \(\sum_j V_{s^j,s}^\dagger V_{s^j,s}\preceq I\). The following result concerns inserting the neighbor-dependent inverse into this sum.

\begin{mainprop}[A physical permutation]\label{prop:counter}
For fixed \(0<\rho<1\) there is no finite \(C_\rho\) independent of \(n\) such that every real orthogonal \(V\) and all block test matrices \(F(s)\) satisfy
\begin{equation}\label{eq:false}
 \sum_{s:\sigma(s)=1}\sum_{j=1}^{N}
     \|F(s)L_{s,j}V_{s^j,s}^\dagger\|_F^2
 \le C_\rho\sum_{s:\sigma(s)=1}\|F(s)\|_F^2 .
\end{equation}
Without \(L_{s,j}\), the bound holds with constant one.
\end{mainprop}
\begin{proof}
Use the sector bases of physical rows two and three as auxiliary coordinates, with dimension \(d^2\). For each positive \(s\) assign a distinct set \(f_s,e_{s,1},\ldots,e_{s,N}\) of basis vectors. They fit since \(n2^{n-2}\le d^2\). Identify the labels on the two sides. Fix \(\ket{s,f_s}\) and use the disjoint three-cycles
\begin{equation}\label{eq:cycle}
 \ket{s,e_{s,j}}\ \longmapsto\
 \ket{s^j,e_{s,j}}\ \longmapsto\
 \ket{s^j,f_s}\ \longmapsto\
 \ket{s,e_{s,j}} .
\end{equation}
Every unused coordinate keeps its label. Take \(F(s)=\ket{f_s}\bra{f_s}\). Within the group assigned to \(s\), \(D_s\) fixes \(f_s\) and kills the \(e_{s,j}\). The block \(D_{s^j}\) sends \(e_{s,j}\) to \(f_s\) and kills \(f_s\). Thus \(D_s^\dagger D_{s^j}=\ket{f_s}\bra{e_{s,j}}\) on this group. Its square is zero. It follows that
\[
 F(s)L_{s,j}V_{s^j,s}^\dagger=\rho^2\ket{f_s}\bra{e_{s,j}}
\]
with zero extension to all other groups. The ratio of the two sums in \eqref{eq:false} is \((n-1)\rho^4\). The assertion without the inverse follows by the fixed-column inequality above.
\end{proof}

The permutation uses only physical sector coordinates. Tensoring it with one fixed flip on each remaining row gives a joint orthogonal map. Its absolute score is at most the product of the \(n-3\) remaining \(v\)'s. This product has expectation \(c^{\,n-3}\), so the map has vanishing hit probability at every fixed positive threshold. Proposition~\ref{prop:counter} excludes the unweighted estimate \eqref{eq:false}. Estimates retaining the actual \(x_s\), the paired columns and their dependence on the message remain possible.

\section{Scope of the results}\label{sec:scope}
Theorem~\ref{thm:small} resolves two logarithmic orders for small alphabets. Theorem~\ref{thm:decay} describes the optimal capacity on a range where every fixed positive threshold is rarely attained. The difference arises because an address selected from every row gives a positive but decreasing score on typical records. The constant in \eqref{eq:typ} describes this specific selection rule.

The exponent bounds in Theorem~\ref{thm:exponent} leave open the mass of an optimal unrestricted cover at rate \(9/4\). A restriction on the nonzero matrix entries of a map does not follow from the number of paid labels. The general interval \eqref{eq:interval} is unchanged. The results do not decide whether the two capacity objectives require different leading communication costs.

\lead{Authorship and assistance.}
Rui Hao directed the research on classical communication and quantum recovery for the toric code under Gaussian position measurements. This paper continues his study of sign and magnitude information in that model. OpenAI's ChatGPT and Codex assisted with the mathematical development and internal review. AI tools drafted the entire English text and \LaTeX{} source from earlier mathematical work and review notes, reorganized the proofs, prepared and ran the computational checks, and checked the typesetting. Rui Hao has reviewed and understood parts of this work, including the main conclusions, without independently verifying every proof. He has authorized public posting of this version and its verification materials.

\lead{Verification.}
The source archive includes seven programs and their reference logs in \texttt{anc/}. Run \texttt{python3 -IB anc/replay.py} from the extracted source directory with NumPy and SciPy installed. The checks cover finite identities and numerical integrals. No quantum hardware experiment was performed.

\label{lastpage}
\end{document}